\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=30mm,top=30mm,bottom=30mm,headheight=14pt,headsep=15pt,footskip=30pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,booktabs,microtype,xcolor,fancyhdr}
\definecolor{ink}{HTML}{113B51}
\definecolor{link}{HTML}{075E70}
\usepackage[colorlinks=true,allcolors=link,bookmarksnumbered]{hyperref}
\usepackage{titlesec}
\titleformat{\section}{\large\bfseries\color{ink}}{\thesection.}{.55em}{}
\titlespacing*{\section}{0pt}{12pt}{8pt}
\titleformat{\subsection}{\normalsize\bfseries\color{ink}}{\thesubsection.}{.55em}{}
\titlespacing*{\subsection}{0pt}{9pt}{4pt}
\newcommand{\mast}[1]{\thispagestyle{plain}
\noindent{\sffamily\small\color{link}\textbf{COMBINATORICS}\hfill 13 DECEMBER 2026}\par
\vspace{3pt}\hrule height .5pt\vspace{16pt}
\noindent{\color{ink}\LARGE\bfseries #1\par}
\vspace{11pt}\noindent{\large Kaibo Wang}\par\vspace{16pt}}
\newcommand{\F}{\mathcal F}
\newcommand{\A}{\mathcal A}
\newcommand{\HH}{\mathcal H}
\newcommand{\PP}{\mathcal P}
\newcommand{\D}{\mathcal D}
\newcommand{\Z}{\mathcal Z}
\newcommand{\W}{\mathcal W}
\newcommand{\I}{\mathcal I}
\newcommand{\emp}{\varnothing}
\newcommand{\ind}{\mathbf 1}
\newcommand{\idn}[1]{\textnormal{\small\ttfamily\detokenize{#1}}}
\newcommand{\topic}[1]{\par\smallskip\noindent{\bfseries\color{ink}#1.}\enspace}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\newtheorem{formal}[theorem]{Formal lemma}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\msc}{\noindent{\small\textit{2020 Mathematics Subject Classification.} 05D05, 05A05.}}
\allowdisplaybreaks[1]
\newcommand{\running}{Union-closed families with at most 78 members}
\hypersetup{pdftitle={A Lean proof of the union-closed sets conjecture for families with at most 78 members},pdfauthor={Kaibo Wang}}
\begin{document}
\mast{A Lean proof of the union-closed sets conjecture\\[3pt] for families with at most 78 members}
\noindent\textbf{Abstract.}
We prove that every union-closed family of at most 78 distinct finite sets containing a nonempty set has an element in at least half of its members. The size of the union is unrestricted. In a counterexample minimizing family size and then support size, deleting any active coordinate identifies at least five pairs of sets. A cut at a least frequent element then separates common and varying coordinates. We count the preimages of union with a fixed member inside a trace class, obtaining a stronger bound when the image meets the union of the empty-trace class in four points. The remaining cases are proved in Lean~4. The accompanying electronic supplement contains the complete formal proof and a program for replaying the project declarations used by the main theorem.

\section{The result and its scope}
For a finite family \(\F\) of distinct finite sets write \(U=\bigcup\F\), \(m=|\F|\), \(n=|U|\), and
\[
 f_{\F}(x)=|\{A\in\F:x\in A\}|.
\]
Call \(\F\) \emph{union-closed} if \(A\cup B\in\F\) for all \(A,B\in\F\). An element of \(U\) is \emph{abundant} if its frequency is at least \(m/2\).

\begin{theorem}\label{thm:main}
If \(\F\) is union-closed, \(U\ne\emp\), and \(m\le 78\), then some \(x\in U\) satisfies \(2f_{\F}(x)\ge m\).
\end{theorem}
In particular, when \(m=78\), some element occurs at least 39 times. The empty set is allowed. The hypothesis on \(U\) excludes the empty family and the family consisting only of the empty set.

Bounds in terms of \(m\) and \(n\) answer different questions. For instance, replacing each point by a disjoint block of copies preserves \(m\) and all column frequencies while making \(n\) arbitrarily large. Bruhn and Schaudt \cite{BS} survey the classical reductions, including the 50-member bound. Roberts and Simpson \cite{RS} relate the minimum possible number of members to the minimum support of a counterexample. The 12-point theorem of Vu\v{c}kovi\'c and \v{Z}ivkovi\'c \cite{VZ} concerns the other parameter.

This paper gives a formal proof of the bound in \cite{W}. Long \cite{Long} reports a stronger numerical bound of 400 members by a different computer-assisted argument. Our purpose is to make the 78-member argument checkable in Lean, independently of those computations. In particular, the small-support cases used below are proved within the bounded problem.

\smallskip\msc\par
\noindent{\small\textit{Keywords.} Frankl's conjecture, union-closed families, traces, formal proof.}

\newpage
\section{Normalizing a counterexample}\label{sec:norm}
Call a family with \(U\ne\emp\) a \emph{counterexample} if it is union-closed and every point has frequency strictly below \(m/2\). Assume Theorem~\ref{thm:main} fails. Minimize \(m\) over counterexamples, then \(n\) among those of size \(m\). All subsequent applications of minimality concern families in the same ambient type.

\begin{lemma}\label{lem:norm}
A minimum as above may be chosen with \(\emp\in\F\). It then has
\[
 m=2k+1,\qquad 1\le k\le38,\qquad f_{\F}(x)\le k\quad(x\in U).
\]
Distinct points of \(U\) have distinct incidence columns. Every nonempty member has size at least three.
\end{lemma}
\begin{proof}
There are at least three members, since a point in a nonempty member is abundant for \(m\le2\). If \(\emp\notin\F\), replace a member \(R\) of minimum size by \(\emp\). A union of two remaining sets cannot equal \(R\), since either operand would be contained in \(R\) and hence equal to it. The replacement preserves closure, leaves a nonempty member, and increases no frequency. Minimality of the support therefore persists.

For \(m=2k\), all frequencies are at most \(k-1\). Deleting \(\emp\) keeps these frequencies unchanged, giving a smaller counterexample since \(2(k-1)<2k-1\). This proves the displayed assertions.

If two points have identical columns, delete one point from every set. The other point determines the deleted bit, so the projection is injective. It commutes with unions and preserves all remaining frequencies, contradicting minimality of \(n\).

Finally, if \(D\in\F\) has size one or two, the map \(A\mapsto A\cup D\) injects the members disjoint from \(D\) into those containing \(D\). For a singleton this gives abundance directly. For a pair, the members meeting it once contribute one to the sum of its two frequencies, and those containing it contribute two. Thus the sum is at least \(m\), again impossible.
\end{proof}

The parity step has a useful form that does not refer to a minimum. Let \(A_r\) mean that abundance holds for all union-closed families with \(U\ne\emp\) and \(m\le r\). Let \(E_k\) mean that it holds for all union-closed families of size \(2k+1\) containing \(\emp\). For \(k\ge1\),
\begin{equation}\label{eq:parity}
 A_{2k+2}\quad\Longleftrightarrow\quad A_{2k}\ \wedge\ E_k .
\end{equation}
Indeed the forward direction is immediate. For the reverse, first apply the minimum-member replacement to a family of size \(2k+1\). For size \(2k+2\), remove a minimum member and apply the odd case. Its witness occurs at least \(k+1\) times, which also suffices in the original family.

\begin{lemma}[Four points]\label{lem:four}
A four-element set contains at most two triples belonging to \(\F\).
\end{lemma}
\begin{proof}
Suppose \(D\) contains three such triples. Then \(D\in\F\) by closure. Group the members by their intersection with \(U\setminus D\). In each nonempty group the traces on \(D\) form a union-closed family containing \(D\), since we may take the union with \(D\). Write \(e,s,t\) for the numbers of empty, singleton and triple traces. If \(e=1\), joining the member with empty trace to the three triples gives \(t\ge3\). Also \(t\ge\binom{s}{3}\) by closure.

The sum of trace sizes minus twice the group size is \(2+t-s-2e\). For \(e=0\) it is nonnegative by \(t\ge\binom{s}{3}\) and \(0\le s\le4\). For \(e=1\) use \(t\ge3\) when \(s\le3\) and \(t=4\) otherwise. Summing yields \(2m\le\sum_{x\in D}f_{\F}(x)\le4k\), contrary to \(m=2k+1\).
\end{proof}

\newpage
\section{At least five pairs in every coordinate}\label{sec:pairs}
Fix any \(z\in U\). Separate the members according to whether they contain \(z\), and erase \(z\) in the second part. Write
\[
 \A=\{B\in\F:z\notin B\},\qquad
 \HH=\{B\setminus\{z\}:B\in\F,\ z\in B\}.
\]
Both families are union-closed, and \(B\cup T\in\HH\) whenever \(B\in\A\) and \(T\in\HH\). Put \(\PP=\A\cup\HH\), \(\D=\A\cap\HH\) and \(\ell=|\D|\). Each member of \(\D\) corresponds to a pair \(B,B\cup\{z\}\in\F\) with \(z\notin B\). Counting the projected members with multiplicity gives
\begin{equation}\label{eq:proj}
 |\PP|+\ell=2k+1,\qquad f_{\PP}(b)+f_{\D}(b)=f_{\F}(b)\le k\quad(b\ne z).
\end{equation}

\begin{prop}\label{lem:five}
For every active point \(z\), one has \(\ell\ge5\).
\end{prop}
\begin{proof}
We have \(\ell\le|\HH|\le k\), so \(|\PP|\ge k+1\ge2\). If \(\ell=0\), then \(\PP\) is a counterexample of the same size with smaller support. Hence \(\ell>0\). Let \(L=\bigcup\A\). We have \(L\in\A\), and joining it to any member of \(\D\) shows \(L\in\D\).

For \(b\in L\), equation~\eqref{eq:proj} gives \(f_{\PP}(b)\le k-1\). For \(b\notin L\), all occurrences in \(\PP\) lie in \(\HH\setminus\D\), giving \(f_{\PP}(b)\le k-\ell\). By minimality of \(m\), the smaller union-closed family \(\PP\) has an abundant point \(x\). Consequently \(2k+1-\ell\le2(k-1)\), so \(\ell\ge3\).

Suppose \(\ell=3\) or \(4\). Abundance forces \(f_{\PP}(x)=k-1\) and \(x\in L\). Thus \(L\) is the only member of \(\D\) containing \(x\). At least \(\ell-1\) upper members miss \(x\), so
\[
 |\mathcal C|\ge(k-1)-(k-\ell+1)=\ell-2,\quad
 \mathcal C=\{B\in\PP\setminus\HH:x\in B\}.
\]
Every \(b\) with \(f_{\PP}(b)>k+1-\ell\) lies in \(L\) and is missed by some \(Q\in\D\), by~\eqref{eq:proj}. For every \(B\in\mathcal C\) the union \(B\cup Q\) belongs to \(\D\) and contains \(x\). It equals \(L\), forcing \(b\in B\).

Delete \(\ell-2\) members of \(\mathcal C\) in order of increasing size. Closure persists at every step. Indeed, a union in \(\mathcal C\) has neither operand in \(\HH\) and at least one operand containing \(x\). That operand is in \(\mathcal C\), so a minimum remaining member of \(\mathcal C\) cannot be generated after deletion. The resulting family has \(2(k+1-\ell)+1\) members, at least three. Every frequency formerly above \(k+1-\ell\) drops by \(\ell-2\) and is now at most \(k+1-\ell\). This contradicts minimality.
\end{proof}

\begin{cor}\label{cor:gap}
If \(a\ne b\) and every member containing \(a\) contains \(b\), then \(f_{\F}(b)\ge f_{\F}(a)+5\).
\end{cor}
\begin{proof}
Apply Proposition~\ref{lem:five} at \(b\). In each of the five pairs the member missing \(b\) must miss \(a\). The other member therefore contains \(b\) and misses \(a\). These five distinct members contribute to the frequency difference.
\end{proof}

In particular, a chain of \(s\) strict implications consumes at least \(5s\) units of frequency between its endpoints. This will control the sizes of the trace classes in Section~\ref{sec:nine}. The freedom to cut at any point in Proposition~\ref{lem:five} is essential here.

\newpage
\section{A cut at a least frequent point}\label{sec:cut}
Choose \(z\) with minimum frequency \(h=f_{\F}(z)=|\HH|\). Retain the two layers \(\A,\HH\) from Section~\ref{sec:pairs}. The upper layer contains \(U\setminus\{z\}\) since \(U\in\F\). Put
\[
 J=\bigcap_{T\in\HH} T,\qquad V=U\setminus(J\cup\{z\}),\qquad j=|J|,\qquad d=|V|.
\]
Thus \(n=1+j+d\). Every upper member is determined by its intersection with \(V\), so \(h\le 2^d\). We next relate \(d\) to the lower frequencies.

\begin{lemma}\label{lem:threshold}
For each \(b\in V\) we have \(f_{\A}(b)\le k-d\). Consequently \(h\ge2d+1\).
\end{lemma}
\begin{proof}
For \(x\in V\), let \(R_x\) be the union of all upper members missing \(x\). There is at least one, and \(R_x\in\HH\). In either layer a member misses \(x\) exactly when it is contained in \(R_x\). Indeed, for \(B\in\A\) missing \(x\), the upper member \(B\cup R_x\) misses \(x\) and so equals \(R_x\). In particular the \(R_x\) are distinct by Lemma~\ref{lem:norm}.

Fix \(b\) and choose an inclusion-minimal \(R_c\) among the \(R_x\subseteq R_b\). Whenever a member contains \(b\), it contains \(c\). Moreover \(c\) belongs to every \(R_x\) other than \(R_c\), since a missing occurrence would give \(R_x\subseteq R_c\). Together with the top upper member this gives \(f_{\HH}(c)\ge d\). Thus
\[
 f_{\A}(b)\le f_{\A}(c)=f_{\F}(c)-f_{\HH}(c)\le k-d.
\]
The family \(\A\) has \(2k+1-h\ge k+1\) members and is smaller than \(\F\). By minimality it has an abundant point, necessarily in \(V\), since each \(i\in J\) has \(f_{\A}(i)\le k-h<|\A|/2\). It follows that \(2k+1-h\le2(k-d)\).
\end{proof}

\begin{lemma}\label{lem:slack}
Suppose \(j\ge1\) and let \(g=|\{B\in\A:J\subseteq B\}|\). Then \(g\ge5\), and there is an integer \(t\ge0\) with
\begin{equation}\label{eq:slack}
 h+j+g+t=k+1.
\end{equation}
For every nonempty proper \(I\subset J\), at most \(t+1\) members \(B\in\A\) have \(B\cap J=I\).
\end{lemma}
\begin{proof}
Every member of \(\D\) contains \(J\), so \(g\ge5\). For \(i\in J\), let \(Q_i\) be the union of the lower members missing \(i\), a collection containing \(\emp\). The \(Q_i\) are distinct, since the upper layer contains all of \(J\). Their traces on \(J\) are also distinct. Equal traces at \(i\) and \(i'\) would imply \(Q_i\subseteq Q_{i'}\) and the reverse inclusion.

Fix \(i\in J\). Choose \(Q_c\) minimal among the \(Q_b\subseteq Q_i\). As before, \(c\) lies in the other \(j-1\) selected members \(Q_b\), and every occurrence of \(i\) implies \(c\). Counting also the \(h\) upper members and \(g\) full lower traces gives \(h+j-1+g\le k\). This defines \(t\) in~\eqref{eq:slack}. If \(i\in I\), there are at most \(t\) further occurrences of \(c\) and at most one selected member of trace \(I\).
\end{proof}

\begin{cor}\label{cor:proper}
When \(j\ge2\), at least five lower members have a nonempty proper trace on \(J\).
\end{cor}
\begin{proof}
Choose \(i\in J\). Each of the five pairs at coordinate \(i\) lies wholly in \(\A\), since a member missing \(i\) cannot contain \(z\), and adding \(i\) does not add \(z\). If the smaller member meets \(J\), use that member. Otherwise use the larger one, whose trace is \(\{i\}\). Distinct pairs give distinct members, as erasing \(i\) recovers the smaller member of the pair.
\end{proof}

\newpage
\section{Preimages of union in a trace class}\label{sec:preimage}
Group lower members by their traces on \(J\). Define
\[
 \Z=\{B\in\A:B\cap J=\emp\},\quad M=\bigcup\Z,\quad
 \W_I=\{S\in\A:S\cap J=I\}\quad(\emp\ne I\subseteq J).
\]
Here \(\emp,M\in\Z\) and \(M\subseteq V\). Fix a nonempty class \(\W=\W_I\), and set
\[
 a=|\Z|,\quad p=|M|,\quad w=|\W|,\quad
 r(S)=|S\cap M|,\quad N=\sum_{S\in\W}r(S).
\]
For \(T\in\W\), the map \(B\mapsto B\cup T\) sends \(\Z\) to \(\W\). Its fibres
\(P_S=\{B\in\Z:B\cup T=S\}\) satisfy \(\sum_{S\in\W}|P_S|=a\).

\begin{lemma}\label{lem:count}
If \(a\ge4w\), then \(r(S)\ge3\) throughout \(\W\). If also \(r(T)=3\), then for every \(S\in\W\),
\begin{equation}\label{eq:count}
 2|P_S|+21\ \le\ 7r(S)+4\ind_{\{S=T\}} .
\end{equation}
\end{lemma}
\begin{proof}
Put \(D=S\cap M\), \(X=T\cap M\). Every \(B\in P_S\) satisfies \(B\subseteq D\) and \(D\setminus B\subseteq X\). The map \(B\mapsto D\setminus B\) is injective, so \(|P_S|\le2^{r(T)}\). If \(r(T)\le2\), only \(\emp\) maps to \(T\), by Lemma~\ref{lem:norm}. Hence \(a\le1+4(w-1)\), a contradiction. This applies to every choice of \(T\).

Now fix \(r(T)=3\) and write \(u=r(S)\). Empty fibres satisfy~\eqref{eq:count} automatically. For a nonempty fibre we have \(X\subseteq D\). If \(u=3\), then \(D=X\), whence \(S=T\) and the only possibilities for \(B\) are \(\emp,D\). If \(u=4\), the empty set is impossible. Apart from \(D\), there are at most two triples by Lemma~\ref{lem:four}. If \(u=5\), the missing subset cannot be all of \(X\), since that would give \(|B|=2\). The respective bounds on \(|P_S|\) are therefore \(2,3,7\). For \(u\ge6\) use \(8\). These four bounds give~\eqref{eq:count}.
\end{proof}

\begin{prop}\label{prop:pay}
If \(p\ge6\), \(a\ge4w\) and some member has rank three, then
\begin{equation}\label{eq:pay}
 a+6\le 8w,\qquad 21w+2a+7p\le7N+41.
\end{equation}
\end{prop}
\begin{proof}
Take such a \(T\). Its own fibre has size at most two and all others have size at most eight. At \(S_*=M\cup T\ne T\) we have \(r(S_*)=p\) and \(2|P_{S_*}|+21\le37\). Thus the sum of~\eqref{eq:count} over \(\W\) may be strengthened by adding \(7p-37\) on the left. This gives the second inequality.
\end{proof}

\begin{example}[The role of the four-point restriction]
Let \(M=\{1,\ldots,6\}\) and \(e\notin M\). Take \(\Z\) to consist of \(\emp\) and all subsets of \(M\) of size at least three. Let \(T=\{1,2,3,e\}\) and \(\W=\{T\cup B:B\in\Z\}\). Then \(\Z\cup\W\) is union-closed. The classes are distinguished by the point \(e\), with \(a=43\) and \(w=8\), as every subset of \(\{4,5,6\}\) can be adjoined to \(T\). For \(S=T\cup\{4\}\) there are four preimages, namely the three triples containing \(4\) in \(\{1,2,3,4\}\) and that four-set itself. Thus \(2|P_S|+21=29>28\). The example satisfies the size and closure conditions on the two classes and violates the restriction in Lemma~\ref{lem:four}.
\end{example}

\newpage
\section{A lower bound when every rank is at least four}\label{sec:avoid}
For the other case of the rank calculation we use members of \(\Z\) that avoid prescribed points. The following proof keeps the elements outside \(M\) in the sets being compared. This matters when two members have identical intersections with \(M\).

\begin{lemma}\label{lem:heavy}
Suppose \(p\ge6\), every \(S\in\W\) has \(r(S)\ge4\), and \(q\in\{5,6\}\). Suppose also that for every \(x\in M\) there is a \(B_x\in\Z\) with \(x\notin B_x\) and \(|B_x|\ge q\). Then
\begin{equation}\label{eq:heavy}
 N\ \ge\ 4w+p-4+(q-4)\lambda(w),\qquad
 \lambda(w)=\min\{3,w-1-\ind_{\{w\ge4\}}\}.
\end{equation}
\end{lemma}
\begin{proof}
Call a row \(T\in\W\) light if \(r(T)<q\), and let \(\mathcal B\) consist of the rows of rank at least \(q\) that miss some point of \(M\). At least one row has rank \(p\), by taking the union with \(M\).

Given a light \(T\) and \(x\in M\setminus T\), the row \(T\cup B_x\) belongs to \(\mathcal B\), contains \(T\), misses \(x\), and agrees with \(T\) off \(M\). In particular, there are at least two rows in \(\mathcal B\) containing \(T\). Indeed choose \(y\in B_x\setminus T\), which exists by the rank inequality, and use \(T\cup B_y\) for the second row.

If \(|\mathcal B|\le2\) and there is a light row \(T\), every light row is a subset of both members of \(\mathcal B\). For each \(x\in M\setminus T\) one of these members misses \(x\), and at least one agrees with \(T\) off \(M\). Their intersection is therefore exactly \(T\). There can be at most one light row.

If there are no light rows, at least \(w-1\) rows other than a chosen rank-\(p\) row have rank at least \(q\). If there is exactly one, then \(w\ge4\) and there are \(w-2\) such rows. If there are two or more, there are at least three rows in \(\mathcal B\). In all cases this yields at least \(\lambda(w)\) additional rows of rank at least \(q\). Counting four per row, then the excess from these rows and the chosen rank-\(p\) row, proves~\eqref{eq:heavy}.
\end{proof}

\topic{Combining the bounds}
Write \(D_I=N-4w-p\) for the class of trace \(I\). Suppose \(p\ge6\), \(w\le9\), \(a\ge\max\{28,4w\}\), and the avoidance hypothesis holds for \(q=5\), also for \(q=6\) if \(a\ge39\). Set \(q=5+\ind_{\{a\ge39\}}\). Lemma~\ref{lem:count} leaves two possibilities,
\begin{align}
 D_I&\ge -4+(q-4)\lambda(w) &&\text{if every rank is at least four},\label{eq:H}\\
 D_I&\ge \left\lceil(2a-41)/7\right\rceil-w,\quad a+6\le8w &&\text{if some rank is three}.\label{eq:P}
\end{align}
The second line follows from~\eqref{eq:pay}. Both lines imply \(D_I\ge-4\). In the second line use \(a\ge28\) for \(w\le7\), \(a\ge32\) for \(w=8\), and \(a\ge36\) for \(w=9\). These inequalities explain why counting only the number of images of the union map would lose information.

\topic{A numerical illustration}
Suppose \(a=39\) and \(w=6\). The rank-three alternative permits \(N=24+p\) at the level of~\eqref{eq:pay}, whereas the all-ranks-at-least-four alternative forces \(N\ge26+p\). If instead \(w=5\), the inequality \(a+6\le8w\) fails. The first alternative is then impossible and the estimate \(N\ge22+p\) follows from the avoidance witnesses. The number of members in the empty trace class thus determines which estimates a different trace class can attain.

\newpage
\section{The case of nine varying coordinates}\label{sec:nine}
Assume \(k=38,\ d=9,\ j\ge2,\ 26\le h\le29\). Let \(\I\) consist of the nonempty traces on \(J\) represented in \(\A\). Write \(w_I=|\W_I|\), \(N_I=\sum_{S\in\W_I}r(S)\) and
\[
 y=\sum_{I\in\I}w_I=77-h-a,\qquad
 R=\sum_{I\in\I}N_I,\qquad
 E=h+(h+5-a)_++\ind_{\{a<37\}}+\ind_{\{a<31\}},
\]
where \(s_+=\max\{s,0\}\). The full trace has size \(w_J=g\ge5\). Corollary~\ref{cor:proper} gives \(y\ge g+5\), so \(|\I|\ge2\). Lemma~\ref{lem:slack} gives \(h+g+t\le37\) and \(w_I\le t+1\) for proper traces.

\topic{Formal inputs}
A formal lemma below collects consequences of the Lean derivations in the supplement. Its source references specify where the proof is supplied. For a lemma combining several intermediate estimates, some are local to the indicated declaration. The complete proof of Theorem~\ref{thm:main} includes this electronic part.

\begin{formal}[Nine-coordinate estimates]\label{lem:cap}
Under the assumptions of this section,
\[
  t\ge2,\quad 6\le p\le9,\quad a\ge28,\quad
  2h+2g\le a+34,\quad w_I\le9,\quad 4w_I\le a\quad(I\in\I).
\]
The avoidance assumptions following Lemma~\ref{lem:heavy} hold. Moreover
\begin{equation}\label{eq:cap}
 R\le 4y+4p+E-46 .
\end{equation}
\end{formal}

\noindent\textit{Derivation in the supplement.}
The initial inequalities and avoidance witnesses are constructed in \idn{Nine77V54.lean} within \idn{root_no_nine_77_v54}. To see the origin of~\eqref{eq:cap}, set \(L_0=\sum_{B\in\Z}|B|\). Counting frequencies on \(M\) gives
\[
 R+L_0+\sum_{T\in\HH}|T\cap M|\le38p.
\]
The strengthened upper estimate in \idn{nine_rank_cap_77_v54} of \idn{NineCap77V54.lean} uses the nine upper rows \(R_x\) from Section~\ref{sec:cut} and the top row. It gives
\[
 R+L_0+3(h-10)\le29p+(9-p)(h-10)+7+(h+5-a)_+ .
\]
The lower estimates for \(L_0\), derived in \idn{Nine77V54.lean} using \idn{NineZ77V54.lean}, take the form \(L_0\ge4a-b\), with
\[
\begin{array}{c|ccc}
 p&6,7&8&9\\ \hline
 b&16-p& 2+2\ind_{\{a<38\}} &\ind_{\{a<37\}}+\ind_{\{a<31\}} .
\end{array}
\]
Substitution, using \(a+y=77-h\), gives~\eqref{eq:cap} since the difference between the substituted upper bound and the right side of~\eqref{eq:cap} is
\[
 (9-p)(h-35)+b-\ind_{\{a<37\}}-\ind_{\{a<31\}}\le0.
\]
For \(p<9\) use \(h\le29\) and \(b\le6(9-p)\). For \(p=9\) the expression vanishes. This is the last arithmetic step of \idn{Nine51.capacity77} in \idn{NineScalarV54.lean}. The next step is to exceed this upper bound using the class estimates alone.

\newpage
\subsection{Excluding the possible numbers of traces}
\topic{Two traces}
Choose a point in the unique nonempty proper trace. It occurs in every member counted by \(y\) and in all \(h\) upper members. Thus \(h+y\le38\), giving \(a\ge39\). Both classes have size at least five, and \(y\le12\), hence \(5\le w_I\le7\). We claim \(N_I\ge2w_I+p+12\). In~\eqref{eq:H}, \(q=6\) and \(\lambda(w_I)=3\), giving \(D_I\ge2\). In~\eqref{eq:P}, \(w_I\ge6\) and \(D_I\ge6-w_I\). Both suffice. Summing and using \(E=h\) in~\eqref{eq:cap} gives
\[
 2y+2p+24\le4y+4p+h-46,\qquad
 70\le2y+2p+h\le76-h+18\le68.
\]

\topic{Three traces}
Write the class sizes as \(g,u,v\). We have \(5\le g\le35-h\), \(1\le u,v\le38-h-g\), and \(u+v\ge5\). Consequently \(a=77-h-g-u-v\ge h+g+1\ge32\), so \(E=h+\ind_{\{a<37\}}\). Let \(B_a(w)\) be the smaller of the two lower bounds for \(D_I\) in~\eqref{eq:H} and~\eqref{eq:P}, omitting the second when \(a+6>8w\). A short integer calculation gives the following minima.
\begin{center}
\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
\(h\) &26&27&28&29\\
\midrule
Ordered triples \((g,u,v)\) &105&62&32&13\\
Minimum of \(B_a(g)+B_a(u)+B_a(v)-\ind_{\{a<37\}}\)&\(-9\)&\(-8\)&\(-7\)&\(-7\)\\
\bottomrule
\end{tabular}
\end{center}
For each \(h\), run \(g\) from \(5\) to \(35-h\), then \(u,v\) independently from \(1\) to \(38-h-g\). Retain \(u+v\ge5\) and \(a\ge4\max\{g,u,v\}\). The supplementary script \idn{three_traces.py} evaluates exactly these expressions. In particular the minimum is at least \(h-36\). Thus \(R\ge4y+3p+E-36\), exceeding~\eqref{eq:cap} by at least \(10-p\ge1\). The formal proof uses the inequalities in \idn{Nine51.three77} directly.

\topic{At least four traces}
For the full trace we claim \(D_J\ge E-33\). Indeed \(a\ge2h+2g-34\) yields
\[
 h+(h+5-a)_+\le\max\{h,39-2g\}\le29.
\]
If \(g\ge7\), then \(h\le28\) and \(a\ge32\), so \(E\le29\) and \(D_J\ge-4\) suffices. For \(g=6\) we have \(E\le30\), since \(h=29\) would force \(a\ge36\). For \(g=5\) use \(E\le31\). In these last two cases~\eqref{eq:H} gives \(D_J\ge-1\), while~\eqref{eq:P} gives \(D_J\ge-3\) for \(g=6,\ a\ge30\) and \(D_J\ge-2\) for \(g=5,\ a\ge28\). This proves the claim.

Each proper trace contributes \(N_I-4w_I\ge p-4>0\), and there are at least three. Hence
\[
 R\ge 4y+(p+E-33)+3(p-4)=4y+4p+E-45,
\]
contradicting~\eqref{eq:cap} by one. This completes the nine-coordinate case. The corresponding formal combination is \idn{Nine51.low77} in \idn{NineBalance77V54.lean}.

\newpage
\section{Completing the proof}\label{sec:last}
A \emph{root} consists of the counterexample of Section~\ref{sec:norm} with both minimality properties, the empty member, the odd cardinality parameter \(1\le k\le38\), and the chosen least frequent point \(z\). This is the structure \idn{Frankl78.Root} in \idn{Master.lean}. The declaration \idn{root_exists} constructs such a root from failure of the theorem. All module names below are relative to the directory \idn{Frankl78/} in the source archive.

\begin{formal}[Size and dimension]\label{lem:size}
Every root satisfies \(k=38,\ n\ge11,\ d\ge6\) and \(h+9\le k\). If \(d\ge9\), then \(2d+8\le h\). For \(j\ge4\) the integer \(t\) in~\eqref{eq:slack} satisfies \(t\ge4\).
\end{formal}

\noindent\textit{Formal proof.}
The first assertion is \idn{root_k_eq_38_v53}. The following intermediate statements in its proof successively eliminate the smaller odd sizes.
\begin{center}
\small
\begin{tabular*}{\linewidth}{@{}l@{\extracolsep{\fill}}ll@{}}
\toprule
Excluded \(m\) & Module & Declaration\\
\midrule
\(m\le63\)&\idn{SixtyFourV50}&\idn{root_k_ge_32_v50}\\
\(65\)&\idn{SixtySixV51}&\idn{root_no_65_v51}\\
\(67\)&\idn{SixtyEightV51}&\idn{root_no_67_v51}\\
\(69\)&\idn{SeventyV51}&\idn{root_no_69_v51}\\
\(71\)&\idn{SeventyTwoV51}&\idn{root_no_71_v51}\\
\(73\)&\idn{SeventyFourV52}&\idn{root_no_73_v52}\\
\(75\)&\idn{SeventySixV53}&\idn{root_no_75_v53}\\
\bottomrule
\end{tabular*}
\end{center}
When \(k=37\), the only tuple left by \idn{boundary75_v53} is \((d,j,h,n)=(10,2,28,13)\). The lemma \idn{root_ten_two_v53} excludes it. The remaining estimates in the lemma are obtained as follows.
\begin{center}
\small
\begin{tabular*}{\linewidth}{@{}l@{\extracolsep{\fill}}ll@{}}
\toprule
Conclusion & Module & Declaration\\
\midrule
\(n\ge11\)&\idn{TenAllV51}&\idn{root_ge_eleven_v51}\\
\(d\ge6\)&\idn{LowFourV52}&\idn{root_no_low_77_v52}\\
\(h+9\le k\)&\idn{Boundary75V53}&\idn{common_span_all_v53}\\
\(2d+8\le h\) for \(d\ge9\)&\idn{DimensionNineV49}&\idn{root_nine_v49}\\
\(t\ge4\) for \(j\ge4\)&\idn{FourTraceBridge}&\idn{root_slack_four_v16}\\
\bottomrule
\end{tabular*}
\end{center}
The second row uses \(n\ge11\) and \(k\le38\). The third uses \(k\ge37\), already obtained from the first table. These bounds are deductions about a hypothetical minimum. In particular, no numerical restriction on \(n\) was imposed on the input family.

\topic{Consequences}
Now \(h\le29\) and \(d+j\ge10\). If \(d\ge9\), then \(2d+8\le29\), so \(d\le10\). Thus the possible values of \(d\) are \(6,7,8,9,10\). With \(d=10\) one has \(h\ge28\). If also \(j\ge4\), then~\eqref{eq:slack} and Proposition~\ref{lem:five} give the contradiction
\[
 39=h+j+g+t\ge28+4+5+4=41.
\]

\newpage
\subsection{The last odd size}
The following table lists the terminal exclusions at \(k=38\). Each row gives the module and declaration proving a contradiction from a root and the indicated conditions, with the bounds from Formal Lemma~\ref{lem:size} understood. The extra hypothesis in the fifth row is derived below.
\begin{center}
\small
\setlength{\tabcolsep}{3pt}
\begin{tabular*}{\linewidth}{@{}l@{\extracolsep{\fill}}ll@{}}
\toprule
Conditions & Module & Declaration\\
\midrule
\(d\in\{6,7\}\)&\idn{SixSeven77V54}&\idn{root_six_seven_77_v54}\\
\(d=8,\ j\ge2\)&\idn{Eight77V54}&\idn{root_no_eight_77_v54}\\
\(d\ge9,\ j\le1\)&\idn{Small77V54}&\idn{root_small_77_v54}\\
\(d=9,\ j\ge2\)&\idn{Nine77V54}&\idn{root_no_nine_77_v54}\\
\(d=10,\ j=2\)&\idn{TenTwo77V54}&\idn{root_ten_two_v54}\\
\(d=10,\ j=3,\ h=28\)&\idn{TenThreeGapV53}&\idn{root_ten_three_gap10_v53}\\
\(d=10,\ j=3,\ h=29\)&\idn{TenThreeV53}&\idn{root_ten_three_v53}\\
\bottomrule
\end{tabular*}
\end{center}

\topic{The first two rows}
For \(d=6,7\), the proof bounds the number of lower members of proper nonempty trace left after removing the selected \(Q_i\) of Lemma~\ref{lem:slack}. The available occurrences of each common point in these members are bounded by \(t\). For \(d=8\), the proof compares the total rank in the trace classes with the capacity of the lower layer. For example, when \(p=8\) the bound used for the entire lower layer is
\[
 \sum_{B\in\A}|B\cap M|\le259-2h-\min\{h-18,a-20\}.
\]
Here \(a\ge20\) is established in that branch. The cases \(p=6,7\) use the projected frequency bound instead.

\topic{Small support and changes of the chosen point}
For \(d\ge9,\ j\le1\), the identity \(n=1+d+j\) leaves \(n=11,12\). The 12-point branch invokes \idn{root_twelve_trim_v53} with the frequency gap and implication bounds proved in this case. For \(d=10,\ j=2\), the support has size 13. Define
\[
 S(b)=\{c\in U\setminus\{b\}:\text{every member containing }b\text{ also contains }c\}.
\]
The declaration \idn{root_thirteen_succ_77_v54} in \idn{Small77V54} gives \(|S(b)|\le2\) for every active \(b\). This supplies the extra hypothesis of the fifth row. Arguments that change the distinguished point use separate lemmas, including those in \idn{PivotNine77V54}. Minimal frequency of the new point does not follow from the choice of \(z\).

\begin{proof}[Proof of Theorem~\ref{thm:main}]
A failure gives a root. Formal Lemma~\ref{lem:size} and its consequences leave exactly the cases in the table. Indeed \(d=8\) implies \(j\ge2\), and the fourth row has \(26\le h\le29\), as required in Section~\ref{sec:nine}. In dimension ten with \(j=3\) the only possibilities are \(h=28,29\), the latter giving \(h+9=k\). All cases contradict the indicated formal results. This argument is implemented by \idn{root_no_77_v54} and \idn{no_root_v54} in \idn{MainV54}. The equivalence \idn{target78_iff_no_root} now yields the theorem.
\end{proof}

\newpage
\section{Formal statement and verification}\label{sec:verify}
In \idn{Check78.lean} the theorem \idn{frankl78_expanded} quantifies over an arbitrary type \(\alpha\) and a finite set \(F\) of finite subsets of \(\alpha\). Decidable equality implements finite-set operations and can be supplied classically. The mathematical content of its conclusion is
\[
 \exists x\in\bigcup_{A\in F} A,\qquad |F|\le2\,|\{A\in F:x\in A\}|.
\]
The only hypotheses on \(F\) are binary union closure, a nonempty member and \(|F|\le78\). In \idn{Corollaries78.lean}, \idn{frankl78_witness} expresses the result using a witnessing subfamily and \idn{frankl78_exact} gives the bound 39 at size 78.

\topic{Reproduction}
The supplement contains the checked V54 source archive and separate verification files. The build used Lean 4.19.0 and the Mathlib revision recorded in \idn{lake-manifest.json}. After extracting the source into \idn{source/} beside \idn{verification/}, run the following from \idn{source/}.
\begin{small}
\begin{verbatim}
sha256sum -c SHA256SUMS
lake exe cache get
lake build
lake env lean ../verification/Inspect78.lean
mkdir -p tables
lake env lean --run ../verification/KernelReplay.lean
cmp tables/kernel_dependencies.tsv ../verification/kernel_dependencies.tsv
\end{verbatim}
\end{small}
The local build, statement inspection and replay exited successfully. The replay starts from 2,178 non-project modules. It collects the transitive project dependencies of the expanded theorem, rejects project axioms and unsafe or partial declarations on this path, and replays 11,791 declarations from 404 project modules. Of these, 11,590 are theorem declarations, including generated ones. Before and after replay the reported axioms are \idn{propext}, \idn{Classical.choice} and \idn{Quot.sound}. The historical conditional route through \idn{SmallGround12} is absent from that dependency list. The replay uses the same Lean kernel as the build. Independent review of the formal statement and its interpretation remains valuable.

\topic{The next size}
By~\eqref{eq:parity}, the bound through 80 is now equivalent to abundance for 79-member families containing the empty set. The equivalence is recorded in \idn{Review78.lean}. The latter case remains outside the proof given here.

\medskip\noindent{\small\textit{Preparation.} ChatGPT assisted with the exposition, calculations and preparation of the verification materials. The formal supplement specifies the proof checked by Lean.}

\end{document}